\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[margin=28mm,top=28mm,bottom=28mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,array,enumitem,fancyhdr,xcolor}
\usepackage[bookmarksnumbered=true]{hyperref}
\definecolor{links}{HTML}{1B4864}
\hypersetup{colorlinks=true,citecolor=links,urlcolor=links,linkcolor=links,
pdftitle={Uniform rank bounds and descent for trinomial sextic twists},
pdfauthor={Shichao Yi},pdfsubject={Elliptic curves over complex function fields},
pdfkeywords={Mordell-Weil rank, cyclic covers, complex multiplication, Cartier operator},pdflang={en}}
\setlist{leftmargin=1.75em,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathcal R}\newcommand{\MC}{\mathcal M}
\newcommand{\OO}{\mathcal O}\newcommand{\mm}{\mathfrak m}
\newcommand{\Cart}{\mathcal C}
\DeclareMathOperator{\Hom}{Hom}\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\lcm}{lcm}\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rank}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\numberwithin{equation}{section}

\title{\vspace{-2.2em}\bfseries\LARGE Uniform rank bounds and descent\\[2pt] for trinomial sextic twists}
\author{\large Shichao Yi\\[3pt]\normalsize Soochow University, Suzhou, China}
\date{}
\begin{document}
\maketitle
\vspace{-2.1em}
\begin{abstract}
We study the Mordell--Weil groups over $\C(t)$ of the curves
$y^2=x^3+1+at^n+t^{2n}$, where $3\mid n$ and $a^2\ne4$.
For transcendental $a$ we determine the rank at every level and show that
its maximum is $40$. For nonzero rational $a^2$ the rank is at most $56$,
and every point comes from level $\gcd(n,360)$. More generally, we give
an effective common descent level when the degree of $a^2$ over $\Q$
is bounded. We separate the contribution of holomorphic character
orbits from possible rank jumps. Residues on degenerating covers
restrict the latter, including when the residue prime divides the level.
A finite calculation with the Cartier operator then bounds the excess
rank for nonzero rational $a^2$ by $16$.
\end{abstract}
\smallskip
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 11G05,
secondary 14H40, 14J27.}

\section{Introduction}\label{sec:intro}
Let $a\in\C$, put $R=a^2$, and assume $R\ne4$. For each positive
multiple $n$ of $3$ put
\begin{equation}\label{eq:family}
 E_{n,a}:\ y^2=x^3+1+at^n+t^{2n},\qquad
 \MC_n=E_{n,a}(\C(t)),\qquad r(n,a)=\rk_{\Z}\MC_n .
\end{equation}
We suppress $a$ in $\MC_n$. The quadratic
$1+aS+S^2$ has two distinct nonzero roots. Each has $n$ distinct
$n$th roots, so the polynomial in~\eqref{eq:family} has $2n$ simple
zeros. The substitution $t\mapsto ct$ with $c^n=-1$ exchanges $a$ and $-a$. This explains the role of $R$.

For a multiple $L$ of $3$, say that \emph{descent holds with $L$} if,
for every allowed $n$, setting $g=\gcd(n,L)$ gives an isomorphism
\begin{equation}\label{eq:pull}
 E_{g,a}(\C(s))\longrightarrow E_{n,a}(\C(t)),\qquad
 (X(s),Y(s))\longmapsto (X(t^{n/g}),Y(t^{n/g})).
\end{equation}
The origin maps to the origin. Substitution is injective since $t^{n/g}$
is transcendental. The assertion concerns surjectivity on the entire
group.

\subsection{Results}
Write $[P]$ for the indicator of a statement $P$ and set
\begin{equation}\label{eq:G}
 G(n)=8+4[2\mid n]+4[6\mid n]+8[12\mid n]+16[30\mid n].
\end{equation}

\begin{theorem}[Generic rank]\label{th:generic}
For all $a$ one has $r(n,a)\ge G(n)$. If $a$ is transcendental over
$\Q$, then $r(n,a)=G(n)$ and descent holds with $60$.
In this case the rank is $40$ exactly when $60\mid n$.
\end{theorem}

\begin{theorem}[Rational square parameter]\label{th:rat}
If $R\in\Q^\times$, then
\[
             G(n)\le r(n,a)\le G(n)+16\le56.
\]
For every $R\in\Q$ with $R\ne4$, including $R=0$, descent holds with
$360$. In the binomial case $R=0$ one can take $180$, and the maximum
rank is $68$.
\end{theorem}

\begin{theorem}[Bounded degree]\label{th:degree}
Let $D$ be a positive integer and let $p$ be the least prime
$p\equiv1\bmod6$ with $p>\max(12,5D+1)$. Set
\[
 H_D=2430p^{2(p^D+2)},\qquad L_D=\lcm(1,2,\ldots,H_D).
\]
For all $R$ with $[\Q(R):\Q]\le D$, descent holds with $L_D$ and
\[
                   r(n,a)\le40+H_D(H_D+1).
\]
\end{theorem}

For instance, if $R\in\Q$ and $n=2520$, every affine point has both
coordinates in $\C(t^7)$. For each fixed rational $R$ the $16$ levels
$g\mid360$ with $3\mid g$ suffice. For $R\in\Q^\times$ it remains open in this argument whether
any parameter attains rank $56$.

\subsection{Context and method}
Shioda's calculation for $y^2=x^3+1+t^m$ gives rank at most $68$,
with equality precisely for $360\mid m$ \cite[Theorem~14.4]{SS}.
Usui's lattice results, summarized in \cite[Theorem~2.5]{SZ},
give descent at $\gcd(m,360)$. Here $m=2n$ when $a=0$.
For a fixed $a$, a general stabilization theorem of Dolce and Tropeano
\cite[Corollary~6.2]{DT} applies to $y^2=x^3+1+au+u^2$ over $\C(u)$
after adjoining $u^{1/n}$. It gives a descent integer that may depend
on $a$. Theorems~\ref{th:rat} and~\ref{th:degree} give explicit integers
uniform over the indicated parameter sets. Corollary~\ref{cor:levels} also gives a list of the
possible rank functions for nonzero rational $R$.

When $6\mid n$, dividing $x$ and $y$ by $t^{n/3}$ and $t^{n/2}$,
respectively, gives $Y^2=X^3+t^n+t^{-n}+a$. These equations also
arise from Kuwata's construction. In the notation of
\cite[Theorem~2.1 and Corollary~2.2]{Kl}, take the pair
$y^2=x^3+1$ and $y^2=x^3+cx-a/2$ with $c^3=27(4-a^2)/16$.
Both discriminants are $-432$ and the two $j$-invariants are
$0$ and $432(4-a^2)$. A constant scaling gives the displayed equation.
In particular, their result gives $r(60,a)\ge40$.

We use the cyclic cover on which the twist becomes constant.
The holomorphic orbits in its cohomology account for $G(n)$.
A first-order deformation excludes the remaining orbits at a
transcendental parameter (\S\ref{sec:generic}). For algebraic parameters
we study which homomorphisms on the special fiber can lift. The local
arguments in \S\S\ref{sec:spec}--\ref{sec:pole} treat small parameters,
colliding roots, levels divisible by the residue prime, and poles.
At good reduction the Cartier operator gives a test around an entire
cycle of characters (\S\ref{sec:cart}). The same matrices yield both
the finite sieve for Theorem~\ref{th:rat} and the uniform estimate for
Theorem~\ref{th:degree}.

\section{The rotation action on sections}\label{sec:geo}
Let $D_n$ be the smooth projective model of $w^6=1+at^n+t^{2n}$ and let $E_*:Y^2=X^3+1$. Write
$\zeta=e^{2\pi i/6}$ and $\xi=\xi_n=e^{2\pi i/n}$, so $\xi^{n/3}=\zeta^2$. Define
\[
 \sigma(t,w)=(t,\zeta w),\qquad \tau(t,w)=(\xi t,w),\qquad
 \alpha(X,Y)=(\zeta^{-2}X,\zeta^{-3}Y).
\]

\subsection{Equivariant maps}
A point $P=(x,y)$ gives a map
\[
 f=(x/w^2,y/w^3):D_n\longrightarrow E_*,\qquad f\circ\sigma=\alpha\circ f .
\]
This map, initially defined at the generic point, extends everywhere because $D_n$ is smooth and
$E_*$ is proper. Conversely, for any equivariant map $f=(X,Y)$, both $w^2X$ and $w^3Y$ belong to
$\C(D_n)^{\langle\sigma\rangle}=\C(t)$ and give a point of $E_{n,a}$. These operations respect
addition. The origin corresponds to the constant map with value $O$.

Put $\R=\Z[\zeta]$ and $K=\Q(\zeta)$, with $\zeta$ acting by $\alpha$. Since $\alpha-1$ is a unit,
every constant equivariant map has value $O$. A torsion map has finite image and is therefore
constant, so the group is torsion-free. Choose a totally ramified point as base point. Every
equivariant map takes it to $O$. The universal property of the Jacobian gives
\[
 \MC_n:=E_{n,a}(\C(t))\simeq\Hom_{\mu_6}(J(D_n),E_*).
\]
Homomorphisms between abelian varieties form a finitely generated abelian group, and every nonzero
complex multiplication on $E_*$ is an isogeny. Thus $\MC_n$ is torsion-free over the principal
ideal domain $\R$, hence free of finite rank. The space $V_n=\MC_n\otimes_{\R}K$ has $K$-dimension
$r(n,a)/2$. Define $\tau f=f\circ\tau$. This action makes sense even if $\tau$ moves the base
point.

\subsection{Character orbits}
Represent the eigenvalue $\xi^j$ by $x=j/n\in[0,1)$ and write $x=i/d$ in lowest terms. We use
denominator $1$ for $x=0$. Label each orbit over $K$ by $(d,r)$. If $3\nmid d$, set $r=0$ and use
all reduced numerators. If $3\mid d$, the two orbits have $r=1,2$ and consist of the reduced
numerators $i\equiv r\bmod 3$. Indeed, $K=\Q(\zeta_3)$, so the cyclotomic automorphisms fixing $K$
are given by units $u$ modulo $\lcm(6,n)$ with $u\equiv1\bmod6$. The Chinese remainder theorem
gives the stated orbits. Multiplicity is constant on each orbit.

\begin{lemma}\label{lem:descent}
If every denominator occurring in $V_n$ divides a fixed multiple $L$ of $3$, then the map
\eqref{eq:pull} is surjective at level $n$.
\end{lemma}
\begin{proof}
Suppose all such denominators divide $L$. Then each divides $g=\gcd(n,L)$. Since $\tau^n=1$, the
operator $\tau$ is diagonalizable in characteristic zero. Hence $\tau^g$ acts trivially on $V_n$.
Torsion-freeness gives $\MC_n\hookrightarrow V_n$, so every point is fixed by $\tau^g$. Now
\[
 \C(t)^{\langle t\mapsto\xi^gt\rangle}=\C(t^{n/g}).
\]
Both coordinates of every affine point lie in this field. Putting $s=t^{n/g}$ gives the equation
at level $g$. Conversely, substitution gives an injection since $t^{n/g}$ is transcendental. This
proves \eqref{eq:pull}.
\end{proof}

An individual orbit of denominator $d$ descends to $\ell=\lcm(3,d)$. Apply its projector in
$K[\tau]$ and clear denominators to obtain actual points fixed by $\tau^\ell$. Pullback along
divisibility of levels preserves the fraction $i/d$.

\subsection{Differential multiplicities}
At a finite branch point, $w$ is a local parameter and $dt$ vanishes to order five. At each point
over infinity, $1/t$ is a local parameter and $w$ has a pole of order $n/3$. The two holomorphic
eigenspaces for primitive sixth roots under $\sigma^*$ thus have bases
\[
 \omega_j=\frac{t^{j-1}dt}{w^5},\quad 1\le j<5n/3,\qquad
 \eta_j=\frac{t^{j-1}dt}{w},\quad 1\le j<n/3.
\]
Indeed, the eigenvalue condition forces a differential to be a rational function of $t$ times
$dt/w^5$ or $dt/w$. Regularity rules out finite poles of that function. The orders at infinity
give the degree bounds. The respective eigenvalues are $\zeta$ and $\bar\zeta$.

Decomposing $H^1(D_n,\C)_{\sigma^*=\zeta}$ by the fraction $x$ of the rotation eigenvalue gives
the dimensions below. Here $nx$ must be an integer.
\begin{center}
\begin{tabular*}{0.94\linewidth}{@{\extracolsep{\fill}}lcccc@{}}\toprule
Fraction $x$ & $0$ & $0<x<2/3$ & $2/3$ & $2/3<x<1$\\\midrule
Holomorphic & 1 & 2 & 1 & 1\\
Antiholomorphic & 0 & 0 & 0 & 1\\\bottomrule
\end{tabular*}
\end{center}
The last entry comes from $\overline{\eta_{n-nx}}$. Call an orbit \emph{mixed} if it contains some $x>2/3$.

\subsection{The Hodge criterion}
On the primitive sixth-order part of $H^1(D_n,\Q)$, the operator $\sigma^*$ defines a
$K$-structure. The $K$-space $H^1(E_*,\Q)$ is one-dimensional and is holomorphic at the chosen
embedding, since $\alpha^*(dX/Y)=\zeta\,dX/Y$. The correspondence between complex abelian
varieties up to isogeny and polarizable rational Hodge structures of weight one
\cite[Theorem~4.1]{Milne} identifies rational equivariant homomorphisms with $K$-linear Hodge maps
from this one-dimensional space into the primitive part.

If an orbit is entirely holomorphic at the chosen embedding, it is entirely antiholomorphic at the
other. Sending a basis vector of the source to any $K$-vector in the orbit subspace defines such a
Hodge map. Thus every nonmixed orbit contributes its full dimension. Each mixed orbit contains an
index of holomorphic dimension one, so its multiplicity in $V_n$ is at most one. When it occurs,
its contribution to the integer rank is
\[
 w(d,r)=
 \begin{cases}
 2\varphi(d),&3\nmid d,\\
 \varphi(d),&3\mid d,
 \end{cases}
\]
where $\varphi$ is Euler's totient function.
Here the multiplicity is the dimension at any one character in the orbit.
Indeed, evaluation of a Hodge map on the holomorphic generator of
$H^1(E_*,\C)$ is injective after scalar extension from $K$ at the
chosen embedding, since the full source has $K$-dimension one.

\section{The generic rank and the binomial comparison}\label{sec:generic}
\subsection{A specialization of the Schwarz classification}
\begin{lemma}\label{lem:fractions}
The nonmixed fractions are $0$, $2/3$ and
\[
 \frac13,\quad\frac16,\ \frac12,\quad\frac1{12},\ \frac7{12},\quad
 \frac1{30},\ \frac7{30},\ \frac{13}{30},\ \frac{19}{30},
\]
subject to the denominator dividing $n$.
\end{lemma}
\begin{proof}
The endpoints are fixed over $K$. Suppose $0<x<2/3$, and set
$l=\lcm(6,d)$ where $d$ is the reduced denominator of $x$.
A conjugate over $K$ cannot equal $2/3$, which is fixed.
Thus the orbit is nonmixed exactly when $\{ux\}<2/3$ for every unit
$u\bmod l$ congruent to $1\bmod6$, where braces denote fractional
part. For such a unit,
\[
                  \{ux\}+2\{u/6\}=\{ux\}+1/3.
\]
For $u\equiv5\bmod6$ the sum is three minus the corresponding sum for
$-u$. Hence the condition is precisely the fractional-part criterion
of Ghate and Venkataramana \cite[Definition~1]{GV} for $(x,1/6,1/6)$.

In the dihedral case of \cite[Theorem~1(iii)]{GV}, the repeated entry and the remaining entry give
$1/6+x=1/2$ modulo one. This
relation survives multiplication by a unit since $l$ is even.
In the other cases \cite[Corollary~1]{GV} shows that the reduced
denominator of $x+1/6$ is at most five. The fractions in $(1/6,5/6)$
of denominator at most five give exactly the nine candidates above.
They all pass the test. The first three are fixed, the next two form
one orbit, and the last four form one orbit. This also follows by
selecting the two entries $l/6$ in \cite[Table~2]{GV} in the
non-dihedral cases.
\end{proof}

The contributions to the integer rank are as follows. Keep a column
exactly when its denominator divides $n$.
\begin{center}
\begin{tabular*}{0.96\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}\toprule
Denominator $d$ & 1 & 2 & 3 & 6 & 12 & 30\\
Numerators & 0 & 1 & $1,2$ & 1 & $1,7$ & $1,7,13,19$\\
Integer rank & 2 & 4 & $4+2$ & 4 & 8 & 16\\\bottomrule
\end{tabular*}
\end{center}
Since $3\mid n$, the columns $1$ and $3$ always contribute $8$ together. Adding the other eligible
columns gives $G(n)$. All the denominators divide $60$. For instance, $G(3)=8$, $G(12)=24$ and
$G(60)=40$.

\subsection{A residue computation at the geometric generic point}
\begin{proof}[Proof of Theorem~\ref{th:generic}]
The preceding count proves the lower bound for every parameter.
Suppose $a$ is transcendental. Extend $\{a\}$ to a transcendence basis of $\C$ over $\Q$. Set
$\delta a=1$ and $\delta=0$ on the other basis elements. Separability extends this derivation to
$\C$. Write $F=1+at^n+t^{2n}$. Base change by $c\mapsto c+\varepsilon\delta c$, with
$\varepsilon^2=0$, lifts every map $f$ to the curve $w^6=F+\varepsilon t^n$ with unchanged target.

Pulling an original map back by either of the following local identifications also gives a lift.
On the complement $U$ of the branch points, fix $t$ and set $w_0=w(1-\varepsilon t^n/w^6)^{1/6}$
to map back to the original curve. On the finite chart $V=\{F'\ne0\}$, fix $w$ and use
$t_0=t+\varepsilon t^n/F'$. If $f^*(dX/Y)=H(t)dt/w^5$, the difference of the two local lifts,
divided by $\varepsilon$ in the tangent space of $E_*$, is
\[
 \pm\frac{H(t)t^n}{F'(t)w^5}.
\]
Indeed, subtract from each local lift the global lift furnished by the derivation. Both
differences reduce to the identity, so the invariant differential identifies them with
$\varepsilon$ times regular functions on the two opens. Their difference gives the displayed
expression by the chain rule.

For $2n/3<i<n$, multiply by $\eta_{n-i}$. The sum of the residues at all branch points must
vanish. Indeed, $V$ contains the branch points and a function regular on $U$ can have poles only
there. Writing $H_i=[t^{i-1}]H$, the sum, up to sign, is
\[
 6\sum_{F(\rho)=0}\frac{H(\rho)\rho^{2n-i-1}}{F'(\rho)^2}
 =\frac{12H_i}{n(a^2-4)} .
\]
Here $(a+2\rho^n)^2=a^2-4$. Summing over each set of $n$ roots leaves only indices congruent to
$i$ modulo $n$, and the degree bound excludes $i+n$. Hence $H_i=0$ for all these $i$. Pullbacks of
$dX/Y$ from actual maps span the complex realization of $V_n$ at the chosen embedding by the Hodge
criterion. Every mixed orbit would contain one of the excluded indices, so none occurs. This
proves the equality with $G(n)$. Lemma~\ref{lem:descent} gives descent with $60$, and \eqref{eq:G}
gives the equality criterion.
\end{proof}

\subsection{Inversion and the binomial cover}\label{sec:bin}
The involution $\iota(t,w)=(1/t,w/t^{n/3})$ of $D_n$ satisfies
\[
 \iota\tau\iota=\tau^{-1}\sigma^{-2},\qquad
 \iota^*\omega_j=-\omega_{5n/3-j}.
\]
Thus if the orbit of $x$ occurs, so does the orbit of $\{2/3-x\}$, where braces denote fractional
part. Inversion preserves the range $2/3<x<1$.

We recall the binomial calculation in a form needed below, since we
will use the individual eigenvalues also on components in positive
characteristic. The rank and descent statements agree with
\cite[Theorem~14.4]{SS} and \cite[Theorem~2.5]{SZ}.

Let $a=0$ and use the rotation of order $N=2n$. In the $\sigma^*=\zeta$ part, the holomorphic
fractions lie in $(0,5/6)$ and the antiholomorphic ones in $(5/6,1)$. All have multiplicity one,
and neither endpoint occurs. By the Hodge criterion, an orbit contributes exactly when all its
conjugates lie in $(0,5/6)$. The table lists every possibility. At level $N$ retain only columns
with $d\mid N$.
\begin{center}
\begin{tabular*}{0.96\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrrrr@{}}\toprule
$d$&2&3&4&5&6&9&12&18&24&30&60\\
Number of numerators&1&2&2&4&1&3&2&3&4&4&8\\\bottomrule
\end{tabular*}
\end{center}
For $3\nmid d$ or $r=2$, after checking $d\le6$, test $d-1$. For odd $d$ and $r=1$, test $d-2$,
leaving $d=3,9$. For $d=6v$ and $r=1$, it suffices to find $1\le h\le v$ with $h\equiv5\bmod6$ and
$(h,v)=1$ to exclude the orbit. For $v\equiv0,1,2,3,5\bmod6$, take $v-1,v-2,v-3,v-4,v-6$,
respectively. For $v\equiv4,10\bmod12$, take $v/2-3,v/2-6$, respectively. Only $v=1,2,3,4,5,10$
need direct inspection.

The numerator counts sum to $34$ and the denominators have least common multiple $360$. Thus
$r(n,0)\le68$, with equality precisely when $180\mid n$. The original rotation is the square of
the new one, so all its eigenvalues have order dividing $180$. Lemma~\ref{lem:descent} gives
descent.

\section{Specialization and a residue obstruction}\label{sec:spec}
Assume henceforth that $a$ is algebraic. Extending algebraically closed constants preserves
homomorphisms of abelian varieties, by spreading out over a connected base of finite type and
applying rigidity. Work over $\overline{\Q}$ and fix an embedding into $\overline{\Q}_p$, where
$p\equiv1\bmod6$ is prime. Normalize $v(p)=1$. After the necessary finite extensions, write $\OO$
for the valuation ring, $\mm$ for its maximal ideal, $\varpi$ for a uniformizer and
$k=\overline{\F}_p$ for the geometric residue field. We can complete a maximal unramified
extension to work over a complete discrete valuation ring with this residue field. All roots of
unity are reduced at this same place. The integer $n$ may be divisible by $p$. The covering degree
six is always prime to $p$.

\subsection{Specialization to components}\label{sec:components}
Separate colliding roots on the marked projective line and normalize in the cyclic cover of degree
six. Pass first to a splitting field containing the required roots of unity, then to an extension
of relative ramification index divisible by six. Bouw and Wewers \cite[Proposition~4.5 and
Corollary~4.6]{BW} yield a semistable model. At each scale $t=t_0+\delta z$ where branches
separate, divide out the constant factor, reduce and normalize. In each finite direction the
exponent counts the roots in that direction, taken modulo six after removing sixth powers.
Intermediate components with only two directions lift to rational curves. Automorphisms preserving
the markings act on the model.

Maps of the generic fiber to $E_*$ extend to its good model. After resolving nodes $xy=\varpi^s$
and eliminating indeterminacies \cite[Lemma~54.4.3]{Stacks}, each exceptional fiber is a connected
tree of rational curves and maps to a point. Thus the graph closure projects properly,
quasi-finitely and birationally onto the original normal model, hence isomorphically. Restricting
to the normalizations $D_j$ of the special fiber components and factoring out translations gives a
rotation-equivariant injection
\[
 \MC_n\ \hookrightarrow\ \left(\bigoplus_j\Hom(J(D_j),\bar E_*)\right)^{\sigma,\alpha}.
\]
The superscript denotes tuples intertwining the action on the components (including their
permutation) with $\alpha$ on the target. Translations disappear upon passage to homomorphisms.
Indeed, if all restrictions are constant, the pullback of the line bundle $\OO_{E_*}(O)$ has total
degree zero on the special fiber, hence also on the generic fiber. Equivariance forces the map to
be zero. Likewise, two equivariant special fiber maps agreeing up to translation on each component
differ by one constant by connectedness, and that constant is zero.

\subsection{Reduction of the full homomorphism group}\label{sec:diff}
On a single component $D$ with a base point fixed by $\sigma^b$, let $M$ be the full group of
geometric homomorphisms equivariant for $\sigma^b,\alpha^b$, with $b=1$ or $2$. For $\omega=dX/Y$,
the Cartier formula \cite[\S3.1]{Bridy} gives
\[
 \Cart\omega=c_E\omega,\qquad c_E=\binom{(p-1)/2}{(p-1)/3}\not\equiv0\pmod p .
\]
Thus $\bar E_*$ is ordinary. Its endomorphism ring is an imaginary quadratic order containing the
maximal order $\R$, so equals $\R$. For the $p$-power Frobenius $\pi\in\R$ we have $\R/(\pi)=\F_p$
and an injection
\[
 (M/\pi M)\otimes_{\F_p}k \ \hookrightarrow\
 H^0(D,\Omega^1)_{\sigma^{b*}=\zeta^b},\qquad f\longmapsto f^*\omega .
\]
Represent a homomorphism by a map sending a base point fixed by $\sigma^b$ to $O$. If its
differential vanishes and it is nonconstant, the kernel of the derivation on $k(D)$ is $k(D)^p$,
so both coordinates admit unique $p$th roots. They define another equivariant map, so $f\in\pi M$.
In a shortest dependence after scalar extension, normalize the first coefficient to one, apply
$c_E^{-1}\Cart$ and subtract. Minimality forces all coefficients into $\F_p$, a contradiction.
Cartier is therefore semilinearly invertible on the image. For rotations of order prime to $p$,
distinct eigenvalues remain distinct and the reduced characteristic polynomial preserves
multiplicities. In this argument $M$ is the full equivariant homomorphism group on the special
component. The quotient $\R/(\pi)$ acts on differentials via the derivative, sending $\zeta$ to
its reduction at our fixed place. For a tame rotation one may extend scalars to split its order
and use the integral character idempotents. This gives equality of multiplicities before and after
reduction on $M$, even if the image of the original group in $M$ is not saturated.

\step{Coefficient rule}For a separating variable $z$ we have
\[
 \Cart\left(\sum_j a_j z^j\,dz\right)=\sum_i a_{pi+p-1}^{1/p}z^i\,dz,\qquad
 \Cart(g^p\omega)=g\Cart(\omega).
\]
Writing $\omega=(1/Y)^p(X^3+1)^{(p-1)/2}dX$ leaves only the $X^{p-1}$ term, giving $c_E$. We will
use the same rule on each component.

\subsection{Saturation and multiplicity one}\label{sec:sat}
We distinguish two uses of specialization. First, take a fixed binomial
curve $D$ with tame exponent, with equation $W^6=1\pm u^m$ and $6\mid m$.
Its smooth proper model and the good model of $E_*$ are defined over
$\Z_p$. Apply Elsenhans and Jahnel \cite[Proposition~3.4]{EJ} to their
product over this unramified ring, before any ramified base change.
The result gives a torsion-free cokernel for specialization of geometric Picard groups. Using the
sections at $(0,1)$ and $O$, normalization along both axes in the Picard group splits off the
Poincar\'e summand $\Hom(J(D),E_*)$ compatibly with specialization. Its image is therefore
saturated. Injectivity of specialization gives saturation also on the equivariant part. If $\pi f$
lies in the image, multiplication by $\bar\pi$ puts $pf$ in the image, hence also $f$. Thus
reduction modulo $\pi$ preserves injectivity.

For semistable degenerations we need only the following observation. If an irreducible
$K[\tau]$-summand has multiplicity one in the specialization target and occurs on the generic
fiber, the rationalized image contains the whole summand. Indeed the target is semisimple over $K$
and the isotypic component in question is simple. Here we impose equivariance on the tuples as in
\S\ref{sec:components}. Given a special fiber map $f_0$ in that summand whose component maps glue,
some positive multiple $[N]f_0$ lifts. Clearing rational denominators may give $p\mid N$.

\subsection{Lifting a multiple of a special-fiber map}\label{sec:lift}
We record the obstruction used in all three degenerations. Let
$\mathcal D$ be a proper flat semistable model with geometrically connected
special fiber. Work on its finite thickenings. Let $f_0$ be a map from
the special fiber to $\bar E_*$ and choose local lifts to $E_*$, using
an \'etale cover if needed. Identify the tangent space at the origin by
$\omega$.

\begin{lemma}\label{lem:lift}
Suppose the local lifts agree modulo $(s)$, where $v(s)>1/(p-1)$.
If some positive multiple of $f_0$ lifts globally, then the differences
of local lifts divided by $s$ and reduced modulo $\mm$ form a coboundary
of regular functions. In particular, on a normalized component covered
by a punctured open and neighborhoods of the omitted points, the sum
of the residues of these principal parts against each holomorphic
differential is zero.
\end{lemma}
\begin{proof}
Suppose differences of local lifts in the formal group lie in $(s)$, with $v(s)>1/(p-1)$. In an
integral formal parameter,
\[
 [p](Z)=pZ+pO(Z^2)+O(Z^p),
\]
since $[p]^*\omega=p\omega$ makes the derivative vanish modulo $p$. For $Z\in(s)$ and every positive integer $N$,
\[
       [N](Z)\equiv NZ\pmod{Ns\mm}.
\]
First multiply by the prime-to-$p$ part, then by $p$ successively, using $pv(s)>1+v(s)$ at each step.

Set $J=(Ns)$. The multiplied lifts agree modulo $J$. If $[N]f_0$ lifts globally, its restriction
differs from the glued map modulo $J$ by an infinitesimal constant. Indeed, on a proper flat model
with geometrically connected reduced special fiber, all global functions on each finite thickening
are constants from the base, by induction on the length of the quotient ring. The difference map
factors through an affine neighborhood of $O$ because its reduction is constant. Lift the
resulting constant by smoothness and subtract it, then compare modulo $J\mm$. Flatness allows
division of the local differences by $Ns$, giving regular functions on the special fiber opens.
The leading terms on overlaps must be differences of these functions. On each component the
prescribed principal parts, multiplied by any holomorphic differential, must therefore have
residue sum zero. We work on finite thickenings and choose the required roots of units by Hensel's
lemma. For the last assertion, subtract the
regular functions at the omitted points. The remaining principal parts
are those of a single function regular on the punctured component.
The residue theorem gives the assertion. The same calculation in the
completed local ring applies for an \'etale neighborhood inducing the
same completion.
\end{proof}

\section{Two degenerations at tame levels}\label{sec:tame}
\subsection{Specialization at zero}
\begin{proposition}\label{prop:zero}
If $p\nmid n$, $a\ne0$ and $v(a)>1/(p-1)$, no mixed orbit occurs.
\end{proposition}
\begin{proof} If a mixed orbit occurs, choose an index $2n/3<i<n$ in it. On the special fiber
$D^0:w^6=1+t^{2n}$ this index modulo $n$ has only one holomorphic direction. The rotation of order
$2n$ and \S\ref{sec:diff} imply that all conjugates of $i/(2n)$ lie in $(0,5/6)$. In fact the
index above $i\bmod n$ must be $i$, since $i+n>5n/3$. The full special-fiber homomorphism group
carries the larger rotation, so all conjugates under that rotation must have holomorphic
representatives. The binomial calculation in \S\ref{sec:bin} gives a characteristic-zero map on
the fixed model of $D^0$. By \S\S\ref{sec:diff}--\ref{sec:sat} we can choose one with differential
$Hdt/w^5$ and $H_i$ a unit. Indeed, project to the whole $K$-orbit and clear denominators by $2n$,
a unit. If every such map had $\bar H_i=0$, the index would disappear even after scalar extension.
Multiplicity one modulo $n$ forces some multiple of the reduction to lift to $D_n$.

Use the following two local identifications with the fixed curve and compose them with the chosen map.
\[
\begin{aligned}
 &\text{Off the branch points,} &\quad t_0&=t,& w_0&=w(1-at^n/w^6)^{1/6}.\\
 &\text{On the finite chart } t\ne0, & t_0&=t(1+a/t^n)^{1/(2n)},& w_0&=w .
\end{aligned}
\] For $s=a$, the leading difference divided by $a$ is $\pm\bar Ht^{1-n}/(2nw^5)$. Multiplication
by $\eta_{n-i}$ gives the residue sum at all branch points, up to sign,
\[
 \frac{6}{(2n)^2}\sum_j\bar H_j\sum_{\rho^{2n}=-1}\rho^{j-i-2n}
       =-\frac3n\bar H_i\ne0 .
\]
This contradicts Lemma~\ref{lem:lift}, excluding every mixed orbit.
\end{proof}

\subsection{Collision at a tame level}
\begin{proposition}\label{prop:collision}
If $p\nmid n$ and $v(R-4)>3/(p-1)$, no mixed orbit occurs.
\end{proposition}
\begin{proof}

Here $a$ is a unit. Set $t_{\rm old}=(-a/2)^{1/n}t$ and $w_{\rm old}=(-a/2)^{1/3}w$. Then
\[
 w^6=(t^n-1)^2+\lambda^6,\qquad \lambda^6=(4-R)/R,\qquad
 v(\lambda^2)>1/(p-1).
\]
\step{The model}Over the finite line use two charts, with $z=1/u$ and $H=v_0/u^3$ on their overlap,
\[
 \begin{aligned}
   &wz=\lambda,\quad t^n-1=w^3H,\quad H^2=1-z^6,\\
   &w=\lambda u,\quad t^n-1=\lambda^3v_0,\quad u^6=v_0^2+1 .
 \end{aligned}
\]
These arise by blowing up $(w,\lambda)$ and normalizing. Adjoin the integral element $H$ on the
first chart and $v_0$ on the second. Near $w=0$, the function $t^n-1$ is an \'etale local
parameter. The nodes have equation $wz=\lambda$ and the model is smooth elsewhere. At infinity use
$w/t^{n/3}$. The special fiber has two central components $W_\pm:t^n-1=\pm w^3$. Over each
$t=\bar\xi^j$ lies a tail $T_j:u^6=v_0^2+1$ whose two points at infinity attach to $W_+$ and $W_-$
respectively. Rotation sends $T_j$ to $T_{j+1}$, preserving $u,v_0$.

\step{Multiplicities on the special fiber}Since $\sigma$ interchanges the central components, it
suffices to impose $\sigma^2$-equivariance on $W_+$. The relevant holomorphic differentials have
basis $t^{i-1}dt/w^2$, $1\le i<2n/3$. By \S\ref{sec:diff} the central components cannot contribute
a mixed orbit. On a tail, the only relevant holomorphic direction is $du/v_0$, and
\[
     B(u,v_0)=(-1/u^2,v_0/u^3)
\]
is a nonconstant equivariant map. Its values at the nodes are $(0,\pm1)$, both of order three.
Thus $[3]B$ glues to zero on the remaining components. The differential of $B$ is nonzero, and
\S\ref{sec:diff} bounds the dimension over $K$ by one. The tails are permuted simply transitively,
so their equivariant homomorphisms give the regular representation over $K$.

Suppose a mixed orbit $I\subset\Z/n\Z$ occurs. Put
\[
 a_j=\sum_{i\in I}\xi^{ij}\in\R,\qquad 0\le j<n.
\]
Each sum is an algebraic integer fixed by the Galois group over $K$, so acts on the target by
complex multiplication. Take $[3a_j]B$ on $T_j$ and zero on the central components. This is $n$
times the orbit projection of $[3]B$ supported on $T_0$, since precomposition by $\tau^h$ moves
its support to $T_{-h}$. By multiplicity one as in \S\ref{sec:sat}, some positive multiple $[N]$
of this map must lift.

\step{Residue obstruction}The common map $B$ is $(-z^2,H)$ on the first chart and $[-u:v_0:u^3]$
on the second. Lift by zero off the tails. Near $T_j$ use $[3a_j]B$ on the finite chart after
removing the fibers through the other attachment points. On the overlap $w$ is invertible and
$z=\lambda/w$. With local parameter $X$ at $(0,1)$, the linear coefficient of $[3]$ is a unit,
since $p>3$. Indeed, $X$ is a parameter there and the derivative of $[3]$ on invariant
differentials is multiplication by three. On the $W_+$ side the leading difference is $\lambda^2
c\,a_j/w^2$, where $c$ is a unit independent of $j$.

Choose $i\in I$ with $i>2n/3$ and put $h=n-i$. Since $1\le h<n/3$, the differential $t^{h-1}dt/w$
is holomorphic. With $s=\lambda^2$ in Lemma~\ref{lem:lift} and $t^n-1=w^3$, the residue sum at the
attachment points is
\[
   \frac{3\bar c}{n}\sum_{j=0}^{n-1}\bar a_j\bar\xi^{jh}=3\bar c\ne0.
\]
The last equality follows by finite Fourier orthogonality. This rules out a lift of any positive multiple. \end{proof}

\section{When the residue characteristic divides the level}\label{sec:wild}
\begin{proposition}\label{prop:wild}
Write $n=dp^e$, with $p\nmid d$ and $e\ge1$, and put $h=1/(p-1)$ and $\Delta=v(R-4)$. If some
point does not descend to level $n/p$, then
\begin{equation}\label{eq:wild}
               2e+2h\le\Delta\le 2e+5h .
\end{equation}
\end{proposition}
This closed interval suffices for all the conclusions here. It avoids the critical formal group
term at the right endpoint.

\subsection{The lower endpoint}
Let $S_\pm$ be the roots of $S^2+aS+1$. If $v(a)\ge0$, both are units and $v(S_+-S_-)=\Delta/2$.
Suppose $\Delta/2<e+h$. If $t_1^n=S_+$, $t_2^n=S_-$ and $v(t_1-t_2)\ge h$, first raise to the
$d$th power and then to the $p$th power $e$ times. For units whose difference has valuation at
least $h$, the binomial expansion shows that taking $p$th powers increases this valuation by at
least one. Hence $\Delta/2\ge e+h$, a contradiction.

The preimages of either root differ by roots of unity. Since $v(\zeta_{p^j}-1)=h/p^{j-1}$, each
final cluster at depth $h$ is a unit times $\mu_p$. If $v(a)<0$, the two roots have different
valuations, and we rescale separately at the two valuations. At either scale the roots from the
other set are outside every final cluster. More explicitly, in $t=t_0(1+\mu Z)$ with $t_0$ a
branch point and $\mu=\zeta_p-1$, each factor from outside the cluster becomes constant after
reduction and division by its value at $t_0$. Put $\mu=\zeta_p-1$. The final directions are given
by $(\zeta_p^j-1)/\mu\equiv j$. After scaling, the corresponding component has equation
\[
                              W^6=Z^p-Z .
\]
Set $c=(p-1)/6$. The relevant differentials are $Z^i\,dZ/W^5$ for $0\le i<5c$. To apply the
coefficient rule of \S\ref{sec:diff}, expand
\[
 Z^i(Z^p-Z)^{5c}=\sum_{j=0}^{5c}(-1)^{5c-j}\binom{5c}{j} Z^{i+5c+(p-1)j}.
\]
An exponent is congruent to $-1$ modulo $p$ only if $j\equiv i-c\bmod p$. In the indicated ranges
the only possible index is $j=i-c$. Thus Cartier sends index $i$ to index $i-c$ or annihilates the
differential. Iterating gives zero. By \S\ref{sec:diff}, invertibility on the span of pullbacks
rules out any equivariant homomorphism contribution from these components.

On earlier components the rotations by $\mu_p$ change the coordinate only at relative depth at
least $h$, so they reduce to the identity on each base component. They act trivially upstairs too,
since there are at most six sheets above each generic point and $p>6$. By injectivity of
specialization, $\mu_p$ fixes all points. Taking the invariant field gives descent.

\subsection{The upper endpoint}
Suppose now that $\Delta>2e+5h$. As in Proposition~\ref{prop:collision}, reduce to
$w^6=(t^n-1)^2+D_0$ with $D_0=(4-R)/R$. Take
\[
 C_0=p^{e-1}\mu^p,\quad v(C_0)=e+h,\qquad
 \lambda^6=D_0/C_0^2,\quad v(\lambda^2)=(\Delta-2e-2h)/3>h .
\]
Label each center at depth $h$ by a coset $t_0\mu_p$, $t_0\in\mu_n$. Set $t=t_0(1+\mu Z)$ and $W=w/C_0^{1/3}$. Then
\[
 W^6=G_0(Z)^2+\lambda^6,\quad
 G_0(Z)=\frac{(1+\mu Z)^n-1}{C_0},\qquad
 \bar G_0(Z)=\bar d(Z^p-Z).
\]
Indeed, write $(1+\mu Z)^d=1+\mu Y$, so $\bar Y=\bar dZ$. For the first $p$th power use
$p/\mu^{p-1}\equiv-1$. In subsequent $p$th powers only the linear term survives after scaling,
giving the last formula. Each direction $j\in\F_p$ contains two simple roots given by
$G_0=\pm\sqrt{-1}\lambda^3$, since $\bar G_0'$ is a unit. These clusters account for all $2n$
roots.

We finish the upper bound in~\eqref{eq:wild}. The components preceding depth $h$ are again fixed
pointwise by $\mu_p$. Each center has two intermediate components and $p$ tails
\[
 M_\pm:\ W^3=\pm\bar d(Z^p-Z),\qquad
 T_j:\ U^6=B^2+1,\quad U=W/\lambda,\quad B=G_0/\lambda^3 .
\]
The node chart has $Wz=\lambda$, $H=G_0/W^3$ and $H^2=1-z^6$. On the tail chart $z=1/U$ and
$H=B/U^3$. Near $H=\pm1$, the derivative $G_0'$ is a unit, so the chart is locally \'etale over
$Wz=\lambda$. To check finiteness directly put $q=B^{-1}$, so $G_0q=\lambda^3$. Near the node,
\[
 H^2=(1+q^2)^{-1},\qquad W^3=G_0/H,\qquad z^3=qH,\qquad Wz=\lambda .
\]
Here $1+q^2$ and $H$ are units, and the first three identities prove integrality in that order.
The resulting ring is normal and has the same generic function field as the cover. Thus the charts
come from normalizing over the base node $G_0 B^{-1}=\lambda^3$, as in
Proposition~\ref{prop:collision}. Each tail meets $M_+$ and $M_-$ at its two nodes.

On $M_\pm$, the $\sigma^2$-equivariant calculation uses the basis
\[
 \frac{Z^i\,dZ}{W^2},\qquad 0\le i<2(p-1)/3.
\]
Writing $c'=(p-1)/3$ and expanding $Z^i(Z^p-Z)^{2c'}$, the only possible retained term has
binomial index $i-c'$. Thus Cartier lowers the index by $(p-1)/3$ or kills the differential. These
components therefore contribute nothing. Each tail gives a one-dimensional $K$-space generated by
$F_T=(-U^{-2},B/U^3)$. Rotation permutes the $n$ tails simply transitively, preserving $U,B$ on
them, so we again obtain the regular representation.

\subsection{The obstruction on a pair of tails}
If $\mu_p$ acts nontrivially, choose an irreducible summand on which it does so. Its indices on
$\mu_d$ form a $K$-orbit $I$, and its characters on $\mu_{p^e}$ have exact order $p^e$. Since
$p\nmid6d$, the Chinese remainder theorem identifies the full orbit with the product of $I$ and
all primitive characters of order $p^e$. This summand comes only from the tails and has
multiplicity one. All these representation-theoretic statements concern homomorphism groups
tensored with $K$, even when the order of the rotation is divisible by the residue characteristic.

Label a single tail by $t_0=\xi_d^b\theta$, with $\theta\in\mu_{p^e}$. Define
\[
 c_b=\sum_{i\in I}\xi_d^{ib}\in\R,\qquad
 a_{b,\theta}=c_b\big([\,\theta=\zeta_p\,]-[\,\theta=1\,]\big).
\]
The first factor has Fourier support in $I$. The second has average zero along $\mu_p$, so only
characters of exact order $p^e$ occur. The Fourier matrix of order $d$ is invertible modulo $p$,
hence some $c_b$ is a unit. Take $[3a_{b,\theta}]F_T$ on the tails and zero elsewhere. These maps
glue because $F_T$ sends the nodes to points of order three. The argument in \S\ref{sec:sat}
forces a positive multiple to lift.

\step{Local calculation}The common map
\[
 \left(-D_0^{1/3}/w^2,\ (t^n-1)/w^3\right),\qquad
 D_0^{1/3}=C_0^{2/3}\lambda^2
\]
is $F_T$ on each tail and $(-z^2,H)$ in the node chart. Lift by zero off the tails. Near each tail
and its two nodes take the corresponding multiple of this map, deleting the other tails, earlier
components and other nodes. On the overlap $W$ is invertible and $z=\lambda/W$. As in the tame
collision, after division by $\lambda^2$ the leading difference on $M_+$ has principal part a
common nonzero constant times $\bar a_{b,\theta}/W^2$.

Choose $b$ with $c_b$ a unit and center at $\xi_d^b$. The two nonzero tails attach at $Z=0,1$. The
holomorphic differential $\eta=Z\,dZ/W$ has order $p-7\ge0$ at infinity. Above $Z=j$,
\[
 \Res\big(W^{-2}\eta\big)=\Res\frac{Z\,dZ}{\bar d(Z^p-Z)}=-3j/\bar d .
\]
The factor three is the ramification index. The weighted residue sum is nonzero. Since
$v(\lambda^2)>h$, Lemma~\ref{lem:lift} rules out the lifting of any positive multiple. This
contradiction proves the upper bound in~\eqref{eq:wild} and completes the proof of
Proposition~\ref{prop:wild}. \hfill$\square$

\section{Poles of the parameter}\label{sec:pole}
\begin{proposition}\label{prop:pole}
If $v(a)<0$, every occurring denominator divides $360$. If moreover
$-v(a)>30/(p-1)$, no mixed orbit occurs.
\end{proposition}
\begin{proof}
\step{Two binomial components}Suppose $v(a)<0$. Proposition~\ref{prop:wild} removes all factors of
$p$ from the exponent. Doubling the exponent if necessary, we may assume $6\mid n$ and $p\nmid n$.
Let $\rho,\rho^{-1}$ be the roots of $S^2+aS+1$, with $v(\rho)=-v(a)>0$. Choose $A^n=\rho$ and put
$\lambda=A^2$, $m_0=n/6$. The substitution
\[
 u=A/t,\qquad z=At,\qquad W=c_0wu^{m_0},\quad c_0^6=-1
\]
gives $uz=\lambda$ and $W^6=(1-u^n)(1-z^n)$. Take the degree-six cover of the closure of
$uz=\lambda$ in $\PP^1\times\PP^1$. It is \'etale at the node, and the branch points are simple
roots. At infinity use $W/u^{m_0}$ or $W/z^{m_0}$. The special fiber has two components
\[
 D_u:\ W^6=1-u^n,\qquad D_z:\ W^6=1-z^n .
\]
They meet in the six points $u=z=0$, $W=\beta\in\mu_6$. Rotation acts by
\[
    (u,z,W)\longmapsto(\xi^{-1}u,\xi z,\zeta^{-1}W).
\]
For the ordinary rotation of either variable, the injection of \S\ref{sec:diff} places all
conjugate fractions in $(0,5/6)$. Thus the table in \S\ref{sec:bin} also bounds the denominators
on these components. Composing with the deck transformation of order six preserves the
divisibility by $360$.

\step{An orbit of multiplicity one}Suppose $-v(a)>30/(p-1)$. If a mixed orbit occurred, we could
descend it to level $\lcm(3,d)$ by \S\ref{sec:geo} and pull it back to $n=360$, so $m_0=60$. The
forms $u^{r-1}du/W^5$ and $z^{r-1}dz/W^5$, $1\le r<5m_0$, have rotation indices $5m_0-r$ and
$5m_0+r$ modulo $n$, respectively. Index $5m_0$ is absent. By inversion we may choose an orbit $I$
containing $4m_0<i<5m_0$. Since $i$ is absent on $D_z$, only $D_u$ can contribute $I$.

Put $J=\{5m_0-i\bmod n:i\in I\}$ and $k_0=\min J<m_0$. For $1\le r<60$, the test
$0<(br\bmod360)<300$ for all $(b,360)=1$, $b\equiv1\bmod6$, leaves $6,12,15,20,30,40,42$. Since
$42$ and $6$ lie in the same orbit, the minimum cannot be $42$. Thus $p\nmid k_0$ and
\[
 k_0v(\lambda)=\frac{2k_0(-v(a))}{360}>\frac1{p-1}.
\]

\step{The obstruction at the nodes}By \S\S\ref{sec:bin} and~\ref{sec:sat}, on the smooth model of
$D_u$ we can choose $\psi$ with
\[
 \psi^*\omega=\sum_{r\in J}c_r u^{r-1}\frac{du}{W^5},\qquad c_{k_0}\in\OO^\times .
\]
Start with a $\sigma$-equivariant map from the fixed binomial cover and project to $J$ for the
ordinary rotation of $u$. Multiplication by $360$ clears the projector denominators. The sum of
the $360$ rotations of the projected map is zero. Its homomorphism part vanishes since $0\notin
J$, and an equivariant constant equals $O$. Each attaching point is fixed by this rotation. A
further factor of $360$, also a unit at $p$, therefore sends all six points to $O$. In the local
parameter $X/Y$ at the origin, the leading term at each node is $c\beta^{-5}u^{k_0}$ with
$c=-c_{k_0}/(2k_0)$ a unit. Compare lowest terms in characteristic zero. Regularity on the
integral model gives integral higher coefficients.

Each character for the ordinary rotation on $D_u$ has differential space of dimension at most one.
Thus $I$ has multiplicity one in the sum of the two Hom groups. Glue $\bar\psi$ to zero on $D_z$.
Some positive multiple must lift.

Use $\psi(u,W/(1-z^n)^{1/6})$ on $u\ne0$, zero on $z\ne0$, and $\psi(u,W/B)$ near a node in the
\'etale chart $B^6=1-z^n$, $B(0)=1$. On $u\ne0$, $z=\lambda/u$ is nilpotent on finite thickenings,
so the chosen root is unique. On $z\ne0$, substituting $u=\lambda/z$ and dividing by
$\lambda^{k_0}$ gives principal part $c\beta^{-5}z^{-k_0}$. For clarity, keep $B$ invertible and
remove the branches over $z=0$ with $B\ne1$. In a self-intersection of this \'etale chart distinct
branches can meet only over $z\ne0$, where both maps agree with zero modulo $\lambda^{k_0}$. The
same agreement holds for their $N$-multiples modulo $N\lambda^{k_0}$ by the formal group estimate.
The chosen branch induces the same completed local ring at the node. On the $D_z$ side of this
completion $W/B=\beta$, giving precisely the stated principal part. Since $k_0<60$, pairing with
the holomorphic form $z^{k_0-1}dz/W$ gives residue sum $6\bar c\ne0$ at the six nodes,
contradicting Lemma~\ref{lem:lift}.
\end{proof}

\section{Good reduction and the cycle test}\label{sec:cart}
For $R\in\Q$, $\Delta=v(R-4)$ is an integer. Since $p\ge7$, the closed interval in~\eqref{eq:wild}
lies strictly between $2e$ and $2e+1$. We can therefore remove all factors of $p$ from the
exponent. Assume henceforth that $R\ne0$. If $v(R)>0$, then $v(a)\ge1/2$ and
Proposition~\ref{prop:zero} applies. If $v(R-4)>0$, use Proposition~\ref{prop:collision}. If
$v(R)<0$, use Proposition~\ref{prop:pole}, observing that $-v(a)\ge1/2>30/(p-1)$ for $p\ge67$.
Thus if a mixed orbit occurs, then $v(R)=v(R-4)=0$ at every prime $p\ge67$ used in the sieve.

\subsection{Cartier blocks}
Assume $p\nmid n$ and $v(R)=v(R-4)=0$. Replacing the original variable by $a^{-1/n}t$ gives
$g(t^n)$ with $g(S)=1+S+bS^2$, $b=1/R$. This change preserves rotation. Rationality of $R$ gives
$\bar b\in\F_p$ even when $a\notin\Q$. Put
\begin{equation}\label{eq:blocks}
 M=\frac{5(p-1)}6,\quad c_j=[S^j](1+S+\bar bS^2)^M,\qquad
 Q_h=c_E^{-1}
 \begin{pmatrix}c_h&c_{h-1}\\ c_{h+p}&c_{h+p-1}\end{pmatrix}.
\end{equation}
Set coefficients outside the range equal to zero. For a fraction $x$ in a mixed orbit, put
$x'=\{px\}$ and $h=\lfloor px\rfloor$. From $x'$ to $x$, the normalized Cartier operator takes
$p$th roots of the coordinates and then multiplies by $Q_h$. Index the source and target bases by
$nx'+nv$ and $nx+nu$, respectively, with $u,v\in\{0,1\}$. Since $w^{-5}=w^{-5p}\bar g(t^n)^M$, the
power $S^j$ needed to pass from $t^{nx'+nv-1}$ to the target satisfies
\[
 nx'+nv-1+nj=p(nx+nu)-1,\qquad j=h+pu-v .
\]
Delete the second row if $x>2/3$ and the second column if $x'>2/3$.

Here the block formula uses $\bar b\in\F_p$. For general finite residue fields the coefficient
matrix also undergoes the inverse Frobenius, as in \S\ref{sec:degree}.

\subsection{A necessary condition on every conjugate}
\begin{proposition}\label{prop:cycle}
Assume $R\in\Q^\times$ and good reduction as above. Let $x=i/d\in(2/3,1)$ be reduced with $d\mid
n$, let $l=\lcm(6,d)$ and $f=\ord_d(p)$. Starting at $x$, multiply the truncated matrices
in~\eqref{eq:blocks} from left to right along one full cycle of multiplication by $p$ modulo one.
Write $x_m=\{p^m x\}$. The product is a scalar
\[
 h_i= Q_{\lfloor px_0\rfloor}Q_{\lfloor px_1\rfloor}\cdots Q_{\lfloor px_{f-1}\rfloor},
\]
where each matrix is truncated according to $x_m$ and $x_{m+1}$. If the orbit occurs, then
\begin{equation}\label{eq:cycle}
  h_i^l=1,\qquad h_j=h_i^u
  \quad(j\equiv ui\bmod d,\ u\equiv1\bmod6,\ (u,l)=1,\ j/d>2/3).
\end{equation}
\end{proposition}
\begin{proof}
On the full group of equivariant homomorphisms of the special fiber, let $\Phi$ raise the
coefficients of maps to the $p$th power. The generators are defined over a common finite field, so
$\Phi$ has finite order. Also $\Phi\tau\Phi^{-1}=\tau^p$. The orbit contains a one-dimensional
eigenspace. By \S\ref{sec:diff} the corresponding irreducible representation, if present, has
multiplicity one. On it $\Phi^f$ commutes with $\tau$ and hence belongs to the centralizer
$K(\xi_d)=\Q(\zeta_l)$, since the module has dimension one over this field factor of $K[\tau]$.
Its roots of unity form $\mu_l$, and their images under the embeddings are conjugate.

Let $\mathsf S$ raise the coefficients in the differential basis to the $p$th power, and let $Q$
be the matrix assembled from all the blocks. The differential $v$ of an actual map is fixed by
normalized Cartier. Since $Q$ is defined over $\F_p$, we have
\[
 Q\mathsf S^{-1}v=v\quad\Longrightarrow\quad \mathsf S v=Qv .
\]
Here $\mathsf S v$ is the differential of the image under $\Phi$. This identity holds on the
$\F_p$-span of actual differentials. After linear extension of scalars, $Q$ thus represents
$\Phi$. Consequently the scalar of $Q^f$ on a one-dimensional eigenspace is the reduction of the
root of unity above. Reduce all roots at the same place. If the scalar under one embedding is
$\theta$, the embedding for $ui\bmod d$ gives $\theta^u$. Since $p\nmid l$, the roots stay
distinct. More explicitly, on the orbit summand $\Phi^f$ and $\tau$ commute and both have order
dividing $l$. Their joint character idempotents are integral after an unramified splitting
extension at $p$. Their multiplicities therefore agree before and after reduction. This
proves~\eqref{eq:cycle}.
\end{proof}

\subsection{An example at level sixty}
This calculation also checks the direction of the Frobenius action in
a case where the matrices reduce to scalars.
\begin{corollary}\label{cor:example}
One has $r(60,11\sqrt{-1})=42$.
\end{corollary}
\begin{proof}
Put $i=\sqrt{-1}$. Chahal, Meijer and Top
\cite[Theorem~1.1]{CMT} obtain rank $18$ for
$y^2=x^3-27(t^{12}-11t^6-1)$. Replacing $t$ by a constant multiple
with sixth power of the multiplier equal to $i$, then dividing $x$ by
$3$ and $y$ by $3\sqrt3$, gives $E_{6,11i}$. The contribution
$G(6)=16$ leaves two extra dimensions over $\Q$. At level $6$ the only mixed
fraction is $5/6$. Its pullback remains mixed at level $60$, where
$G(60)=40$. This proves the lower bound $42$.

At $p=421$ we have $\bar b=167$, $c_E=399$ and $p\equiv1\bmod60$.
For $41\le j\le59$ let
\[
 A_j=\left(399^{-1}[S^{7j}](1+S+167S^2)^{350}\right)^{60}
 \quad\text{in }\F_{421}.
\]
Equation~\eqref{eq:cycle} requires $A_j=1$ at each occurring index,
since $l\mid60$. Direct multiplication gives, in increasing order of $j$,
\[
\begin{aligned}
 &(370,385,247,33,33,75,385,33,385,1,\\[-2pt]
 &\hspace{22mm}385,33,385,75,33,33,247,385,370).
\end{aligned}
\]
Only $j=50$ survives. Its orbit is a singleton and its multiplicity
is at most one over $K$, proving the upper bound.
\end{proof}

\begin{remark}
The lower bound $54$ suggested in \cite[p.~10, Remark~2]{CMT}
(arXiv version) would apply to this example. One can locate an issue
independently of the sieve. For an odd polynomial $P$ the operator
$(x(t),y(t))\mapsto(-x(-t),i y(-t))$ on $y^2=x^3+P(t)$ squares
to $[-1]$ and commutes with cubic complex multiplication. Thus the
rationalized group, when finite-dimensional, is a vector space over
$\Q(i,\zeta_3)$ and its rational dimension is divisible by four.
This excludes the intermediate ranks $6$ claimed there for
$t^3 f(t^2)$ and $t^5 f(t^2)$. The calculation above uses the
rank at level six from their Theorem~1.1.
\end{remark}

\section{Bounding the rank for rational square parameters}\label{sec:rat}
Suppose $R\in\Q^\times$. Fix the parameter and consider all mixed orbits occurring at any level
with $3\mid n$. Any finite collection pulls back to a common level by taking the least common
multiple of the original exponents. The following restrictions apply simultaneously to each such
collection.

\subsection{A finite list at the prime seven}
Take $p=7$. By the local results in \S\S\ref{sec:tame}--\ref{sec:cart}, either there are no mixed
orbits, all denominators divide $360$, or $7\nmid d$ and $\bar b\in\{1,3,4,5,6\}$. The table
handles the last case. Each $J$ specifies a forbidden interval $(J/H,(J+1)/H)$.
\begin{center}
\begin{tabular*}{0.94\linewidth}{@{\extracolsep{\fill}}rrlrr@{}}\toprule
$\bar b$ & $H$ & $J$ & Orbits retained & Largest denominator\\\midrule
1 & 147 & 116, 128 & 62 & 690\\
3 & 1029 & 740, 974 & 144 & 3714\\
4 & 1029 & 785, 806, 908, 929 & 107 & 2274\\
5 & 1029 & 737, 821, 893, 977 & 119 & 3252\\
6 & 147 & 107, 137 & 54 & 426\\\bottomrule
\end{tabular*}
\end{center}
Write $H=3\cdot7^s$ and $J=3k+2$. For $x$ in the open interval, its first $s$ base-seven digits
give the $s$-digit expansion of $k$, and $\{7^s x\}>2/3$. In each case the first digit exceeds
$4$, the remaining digits are at most $4$, and the last is less than $4$. Thus the initial and
final spaces are one-dimensional, and every intermediate space is two-dimensional. The
corresponding truncated product in~\eqref{eq:blocks} vanishes, contradicting invertibility of
Cartier on the span of the differentials of actual homomorphisms.

For example, when $\bar b=1$ and $J=116$, we have $k=38=(53)_7$. The normalized coefficients $c_j/c_E$ in order are
\[
  (5,4,5,3,1,3,1,3,5,4,5).
\]
The truncated product $Q_5Q_3$ is $(3,1)(3,5)^{\mathsf T}=14=0$ in $\F_7$. Each remaining entry in
the table can be checked in the same way.

\subsection{A bound for the enumeration}
Choose one of the indicated forbidden intervals of length $1/H$. Fix one admissible nonzero
numerator class modulo three. For $3\nmid d$ it suffices to test the class of one. Let $s_0$ count
the distinct prime factors of $d$ other than three. By inclusion and exclusion, the number of
admissible numerators in the interval scaled by $d$ is at least
\[
 \frac{d}{3H}\prod_{\ell\mid d,\ \ell\ {\rm prime},\ \ell\ne3}(1-1/\ell)-2^{s_0}.
\]
The counting error in each arithmetic progression is at most one. If $s_0\ge8$, the eight smallest
possible primes already give
$1\cdot4\cdot6\cdot10\cdot12\cdot16\cdot18\cdot22>3\cdot1029\cdot2^8$.
Each additional prime increases the left side by a factor greater than two. This forces a
numerator in the forbidden interval, so $s_0\le7$.

If $d>54H$, the numerator interval has length greater than $54$ and contains $18$ consecutive
candidates in the chosen class modulo three. For even $d$, take the nine odd candidates. At most
six primes remain, excluding at most $2+2+1+1+1+1=8$ of them. For odd $d$, seven primes exclude at
most $4+3+2+2+2+1+1=15$. Indeed, for a progression of length $N$ and step three or six, each prime
$\ell\ge5$ excludes at most $\lceil N/\ell\rceil$ terms. Hence $d\le54H\le55\,566$. Enumeration up
to this bound, using the forbidden intervals, \eqref{eq:cycle}, and inversion, gives the last two
columns. Taking the union over all five rows and adjoining the $33$ mixed orbits with $d\mid360$
gives $235$ labels.

\subsection{A simultaneous sieve}
Start with a family containing only the set of $235$ labels from the preceding enumeration. Use
the following $21$ primes in the indicated order.
\[
\begin{gathered}
307,\ 541,\ 277,\ 79,\ 241,\ 421,\ 337,\ 109,\ 331,\ 409,\ 577,\\
643,\ 709,\ 907,\ 1789,\ 97,\ 127,\ 313,\ 349,\ 487,\ 673.
\end{gathered}
\]
At each step we verify that every remaining denominator is coprime to the current prime $p$. If a
mixed orbit occurs, \S\ref{sec:cart} ensures good reduction here. For each $\bar b\in\F_p^\times$
with $4\bar b\ne1$, let $S_{\bar b}$ consist of the labels in the current union that pass both
\eqref{eq:cycle} and the inversion test. Replace each old set $Y$ by the intersections $Y\cap
S_{\bar b}$ for all such $\bar b$. Discard empty sets and retain only the maximal sets under
inclusion.

For a fixed parameter, all occurring orbits must share the same $\bar b$ at a given prime. Indeed,
one can first pass to the least common multiple of all candidate levels and then reduce. Thus, by
induction, if the actual set is nonempty, some retained set contains it at each step. Allowing
independent residue choices at different primes only weakens the restrictions. The rank bound in
the table is $40+\max_Y\sum_{u\in Y}w(u)$.
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{0.94\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrr@{}}\toprule
Through prime & 7 & 307 & 541 & 241 & 709 & 1789 & 349 & 487 & 673\\\midrule
Maximal sets &1&136&55&25&13&11&7&8&9\\
Size of union &235&88&52&29&20&18&15&15&15\\
Rank bound &43326&2616&1236&564&492&68&68&60&56\\\bottomrule
\end{tabular*}
\end{center}
\subsection{Conclusion for rational parameters}
\begin{proof}[Completion of the proof of Theorem~\ref{th:rat}]
Each row below gives one maximal set. Inversion exchanges the two labels in each pair and fixes
each singleton. Thus if any mixed orbit occurs, the actual set across all levels is exactly one of
these rows. For a fixed exponent we further require $d\mid n$.
\begin{center}
\begin{tabular*}{0.75\linewidth}{@{\extracolsep{\fill}}llr@{}}\toprule
Orbit labels $(d,r)$ & Contribution & Extra rank\\\midrule
$(5,0),(15,1)$ & $2\varphi(5)+\varphi(15)$ &16\\
$(10,0),(30,2)$ & $2\varphi(10)+\varphi(30)$ &16\\
$(8,0),(24,1)$ & $2\varphi(8)+\varphi(24)$ &16\\
$(9,1),(9,2)$ & $2\varphi(9)$ &12\\
$(18,1),(18,2)$ & $2\varphi(18)$ &12\\
$(4,0),(12,2)$ & $2\varphi(4)+\varphi(12)$ &8\\
$(24,2)$ & $\varphi(24)$ &8\\
$(15,2)$ & $\varphi(15)$ &8\\
$(6,2)$ & $\varphi(6)$ &2\\\bottomrule
\end{tabular*}
\end{center}
Every denominator divides $360$. Combining this table with Lemma~\ref{lem:fractions} and the
multiplicity bound in \S\ref{sec:geo} gives
\[
 \boxed{r(n,a)\le G(n)+16\le56\quad(R\in\Q^\times).}
\]
By Lemma~\ref{lem:descent} and the binomial case in \S\ref{sec:bin}, we can take $L=360$ for all
$R\in\Q$ with $R\ne4$. The nine rows give necessary conditions. The argument leaves open which
rows, beyond the cases verified separately, are realized. \end{proof}

\begin{corollary}\label{cor:levels}
For fixed $R\in\Q^\times$ there are integers $m\ge1$ and $c\ge0$ such that
\[
       r(n,a)=G(n)+c[m\mid n]\qquad (3\mid n).
\]
One may take $c=0$, or take $(m,c)$ from
\[
 (15,16),\ (30,16),\ (24,16),\ (9,12),\ (18,12),\
 (12,8),\ (24,8),\ (15,8),\ (6,2).
\]
\end{corollary}
\begin{proof}
If there is a mixed orbit, it belongs to exactly one of the nine rows
above. Inversion forces the entire row. For each label $(d,r)$ in a
row, $\lcm(3,d)$ has the same value $m$ throughout that row. The orbit
descends to $m$ and pulls back to every multiple of $m$, whereas it
cannot occur at any other allowed level. Summing the weights gives $c$.
For example, $r(6,11\sqrt{-1})=18$ forces $(m,c)=(6,2)$, in agreement with
the separate calculation in Corollary~\ref{cor:example}.
\end{proof}

\section{An effective bound in terms of the parameter degree}\label{sec:degree}
\subsection{Reduction to the good case}
Suppose $[\Q(R):\Q]\le D$ with $D\ge1$. Choose the auxiliary prime
\[
 p=p_D:=\min\{p\text{ prime}: p\equiv1\bmod6,\ p>\max(12,5D+1)\}.
\] To see that such a prime exists, let $u$ be the product of all primes up to $\max\{12,5D+1\}$.
Any prime divisor of $u^2+u+1$ lies outside this list. Since $6\mid u$, the order of $u$ modulo
that prime is three, so the prime is congruent to one modulo six.

At any place of $\Q(R)$ above $p$, normalize $v(p)=1$. Every nonzero element of the value group
has absolute value at least $1/D$. If a factor of $p$ in the exponent gave rise to a new point,
\eqref{eq:wild} would imply
\[
 0<v(R-4)-2e\le 5/(p-1)<1/D,
\]
which is impossible. We may thus remove all factors of $p$ from $n$. If $R=0$ or $v(R)<0$, the
denominators already divide $360$. If $v(R-4)>0$, apply Proposition~\ref{prop:collision}. If
$0<v(R)<\infty$, apply Proposition~\ref{prop:zero}, since $v(a)\ge1/(2D)$. In the remaining case
put
\[
 b=\overline{1/R},\qquad k_0=\F_p(b),\qquad q=|k_0|\le p^D,\qquad b(1-4b)\ne0.
\]
\subsection{A transitive group of semilinear transformations}
Use the coefficients $c_j$ of $(1+S+bS^2)^M$ from~\eqref{eq:blocks}, before normalization, so
$M=5(p-1)/6$. Put $A=2(p-1)/3$ and let $F$ take the unique $p$th root of each coordinate. Define
\[
 M_h=\begin{pmatrix}c_h&c_{h-1}\\c_{h+p}&c_{h+p-1}\end{pmatrix},
 \qquad L_h=M_h F.
\]
We claim that the $L_h$ with $0\le h<A$ generate a transitive permutation group on $\PP^1(k_0)$.

The translation $S\mapsto S-1/(2b)$ preserves the coefficient of $S^{p-1}$ because
$\binom{j}{p-1}=0$ in $\F_p$ for $p\le j\le2M$. Completing the square gives
\[
 \det M_0=c_{p-1}=\binom{M}{(p-1)/2}b^{(p-1)/2}
                (1-1/(4b))^{(p-1)/3}\ne0.
\]
Differentiating $(1+S+bS^2)^M$ gives the recurrence
\[
 (j+1)c_{j+1}=(M-j)c_j+b(2M+1-j)c_{j-1}.
\]
Taking $j=h,h+p$ yields $M_{h+1}=M_h T_h$, where
\[
 B_h=-1+\frac{1}{3(h+1)},\qquad
 T_h=\begin{pmatrix}(B_h-1)/2&1\\ bB_h&0\end{pmatrix},
 \qquad 0\le h\le A-2.
\]
The $B_h$ are distinct. The least positive solution of $3(h+1)\equiv1\bmod p$ is
$h+1=(2p+1)/3=A+1$. Thus each $B_h$ is nonzero and all $M_h$ for $0\le h<A$ are invertible. Since
$L_h^{-1}L_{h+1}=F^{-1}T_h F$, it suffices to prove transitivity for $H=\langle T_h\rangle$.

In the coordinate $w=2bX/Y-1$, the map $T_h$ sends $w$ to $B_h^{-1}N(w)$, where
\[
 N(w)=\frac{4b-1-w}{1+w}.
\]
The set of $B_h$ has size $A-1>(p-1)/2$. It therefore meets every multiplicative translate of
itself in $\F_p^\times$. The products $T_iT_j^{-1}$ give all dilations $D_s(w)=sw$ with
$s\in\F_p^\times$, so $H$ also contains $N$.

We apply Faber's classification of finite subgroups \cite[Theorem~D]{Faber}. The group $H$
contains a dilation of order $p-1>5$, ruling out the Klein four group and $A_4,S_4,A_5$. This
dilation fixes only $0$ and $\infty$, which $N$ sends to $4b-1$ and $-1$, respectively. Thus $H$
has no common fixed point and does not preserve the pair $\{0,\infty\}$. This rules out cyclic and
dihedral groups, since any invariant pair for the dilation must consist of the fixed points of its
square. It also rules out a nontrivial normal $p$-subgroup, as a nontrivial finite $p$-subgroup
has a unique common fixed point on the projective line, fixed by its normalizer.

Hence $H$ is conjugate to $\mathrm{PSL}_2(k_1)$ or $\mathrm{PGL}_2(k_1)$ for some subfield
$k_1\subseteq k_0$. For $s\in\F_p^\times\setminus\{1\}$, the projective conjugacy invariant
\[
 \frac{\operatorname{tr}(D_sN)^2}{\det(D_sN)}
       =-\frac{(1-s)^2}{4bs}
\]
belongs to $k_1$. Thus $b\in k_1$ and $k_1=k_0$. Conjugacy here can be taken inside
$\mathrm{PGL}_2(k_0)$ by the finite-field statement of the classification. Both groups act
transitively on $\PP^1(k_0)$, proving the claim.

\subsection{An interval avoided by every occurring orbit}
The inverse of each permutation is a nonnegative power of it, so forward steps suffice. A shortest
path among $q+1$ projective points never repeats a vertex and thus has length at most $q$. Write
$e_1=(1,0)^{\mathsf T}$. Start at the point represented by $L_0e_1$ and end at the unique
projective zero of $e_1^{\mathsf T}L_{p-1}$, which exists since $c_{p-1}\ne0$. We obtain digits
\[
 (d_1,\ldots,d_s)=(p-1,h_1,\ldots,h_{s-2},0),\qquad
 0\le h_j<A,\qquad s\le q+2,
\]
such that $e_1^{\mathsf T}L_{d_1}\cdots L_{d_s}e_1=0$. Up to a nonzero scalar, the Cartier
operator on each block is $FM_h=FL_hF^{-1}$. The projection and inclusion at the two ends are
defined over $\F_p$, so the truncated Cartier product also vanishes. This argument works even when
$b\notin\F_p$.

Put $J=\sum_{j=1}^s d_jp^{s-j}$. The interval
\[
 I=\left(\frac{J+2/3}{p^s},\frac{J+1}{p^s}\right)
 \quad\text{has length}\quad \delta=\frac1{3p^s}.
\]
For $x\in I$, both $x$ and $\{p^sx\}$ exceed $2/3$. Each intermediate fractional part has first
base-$p$ digit less than $A$ and is strictly below $2/3$. Since Cartier is invertible on the span
of pullbacks, every occurring orbit avoids $I$.

\subsection{The uniform bound}
For a reduced denominator $d$, count only numerators in one allowed nonzero residue class modulo
three. If $3\nmid d$, we may take the class of one. Inclusion--exclusion gives at least
$\delta\varphi(d)/3-2^{\omega(d)}$ such fractions in $I$, where $\omega(d)$ counts distinct prime
divisors. As the orbit avoids $I$, we obtain
\[
 \sqrt{\frac d{30}}\ \le\ \frac{\varphi(d)}{2^{\omega(d)}}\ \le\ \frac3\delta.
\]
For the first inequality, $\ell-1\ge2\sqrt{\ell}$ for primes $\ell\ge7$. The exceptional factors
$(\ell-1)/(2\sqrt{\ell})$ for $2,3,5$ have product $1/\sqrt{30}$, and higher prime powers only
improve the ratio. Hence
\[
 d\le30(3/\delta)^2=2430p^{2s}\le H_D:=2430p^{2(p^D+2)}.
\]
Set $L_D=\lcm(1,\ldots,H_D)$. Each index in a mixed orbit contributes at most two to the $\Z$-rank. Thus
\[
 \boxed{r(n,a)\le40+2\sum_{d\le H_D}\varphi(d)\le40+H_D(H_D+1)=:C(D).}
\]
By Lemma~\ref{lem:descent}, all points descend to level $\gcd(n,L_D)$. The bound is coarse but
depends only on $D$. This proves Theorem~\ref{th:degree}. \hfill$\square$

\clearpage
\appendix
\section{Reproducing the finite calculation}\label{sec:rep}
This appendix specifies the enumeration in \S\ref{sec:rat} using only
integer arithmetic. All comparisons of fractions can be made by cross
multiplication. For a label $T=(d,r)$ write $A(T)$ for its reduced
numerators $i$ with $2d<3i<3d$, imposing $i\equiv r\bmod3$ when
$3\mid d$. Discard labels with $A(T)$ empty. For any $i\in A(T)$,
reduce $(5d-3i)/(3d)$ and take its label to obtain the inverse label
$T^\vee$. This is independent of the choice of $i$ by the inversion
formula in \S\ref{sec:bin}. For a set $S$ put
$P(S)=\{T\in S:T^\vee\in S\}$.

\subsection*{Coefficients and cycles}
For each prime and each allowed $b$ compute the coefficients of
$(1+S+bS^2)^M$ modulo $p$. With $c_{-1}=0$ and $c_0=1$, use
\[
 j c_j=(M+1-j)c_{j-1}+b(2M+2-j)c_{j-2},
 \qquad c_{M+j}=b^j c_{M-j}\quad(1\le j\le M).
\]
The recurrence follows by differentiation, and the second identity
by reversing the polynomial. All divisions in this range are by units.
Use zero outside $[0,2M]$ and divide by $c_E$ as in~\eqref{eq:blocks}.

For each $i\in A(T)$ start with the row $(1,0)$ and $j=i$. At every
step write $pj=dh+j'$ with $0\le j'<d$, multiply the row by $Q_h$,
set its second entry to zero if $3j'>2d$, and replace $j$ by $j'$.
Stop at the first return to $i$. The first entry is $h_i$.
The same product can be evaluated on a column in reverse order.
Within one cycle all starts in $A(T)$ give the same scalar, since
cutting at two such starts factors the product into two scalars in
either order. Test~\eqref{eq:cycle} against a fixed start $i_0$,
choosing $u$ by $ui_0\equiv i\bmod d$, $u\equiv1\bmod6$.

\subsection*{Sets and intersections}
\begin{enumerate}
\item Initialize $U$ with all mixed labels of denominator dividing $360$.
For each row $(b,H,\{J\})$ of the table at seven, range over
$1\le d\le54H$ with $7\nmid d$. Use $r=0$ if $3\nmid d$ and both
$r=1,2$ otherwise. Discard a label if for any listed $J$ a numerator
in $A(T)$ satisfies
\[
             \lfloor Jd/H\rfloor+1\le i\le\lfloor((J+1)d-1)/H\rfloor .
\]
Apply the cycle test to the survivors to form $S$. Adjoin $P(S)$ to
$U$. After all five rows, $|U|=235$.
\item Begin with the family $\mathcal Y=\{U\}$. For each subsequent
prime in the order printed in \S\ref{sec:rat}, set $U=\bigcup\mathcal Y$
and check $p\nmid d$ for all its labels. For each $1\le b<p$ with
$4b\not\equiv1\bmod p$, form the subset $S_b\subseteq U$ passing
the cycle test. Construct the new family in a separate set
\[
 \mathcal Y'=\{Y\cap P(S_b):Y\in\mathcal Y,\ b\ \text{allowed}\}.
\]
Delete the empty set and all strict subsets of other members, then
replace $\mathcal Y$ by the remaining family. The same residue $b$
is used for every label in a given intersection.
\item Check the nine final sets in \S\ref{sec:rat} by equality of sets,
verify $d\mid360$ for each surviving label, and sum $w(d,r)$ in each row.
The largest sum is $16$.
\end{enumerate}

\clearpage
\section*{Use of artificial intelligence}
OpenAI's ChatGPT and Codex assisted with mathematical arguments,
literature searches, computation, and the preparation of the English
text. The finite calculations were run using two implementations.
These computations check only the finite arithmetic. The geometric arguments require separate verification.

\end{document}